\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Strong Normalization and Type Safety for the Simply Typed Lambda Calculus via Tait's Computability Predicates in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{STLC.lean}, namespace \texttt{STLCNormalization}) of the core metatheory of the simply typed lambda calculus extended with an uninterpreted base type, a unit type, and Cartesian products, using de Bruijn indices and simultaneous substitutions. Starting from the algebraic laws of variable renamings and simultaneous substitutions, we machine-check: (i) static semantics, generalized weakening and substitution preservation, and Church-style uniqueness of types (\texttt{type\_unique}); (ii) full $\beta/\pi$-reduction, Subject Reduction (\texttt{preservation}, \texttt{multi\_preservation}), Canonical Forms, Progress (\texttt{progress}), and Wright--Felleisen Type Safety (\texttt{type\_safety}); (iii) Confluence (Church--Rosser) for full $\beta/\pi$-reduction via Takahashi's complete development method (\texttt{parStep\_triangle}, \texttt{church\_rosser}) and uniqueness of normal forms (\texttt{normal\_form\_unique}); (iv) Strong Normalization (\texttt{strong\_normalization}) via Tait--Girard reducibility candidates (\texttt{Red}, \texttt{red\_candidates}, \texttt{red\_beta\_exp}, \texttt{red\_fst\_pair}, \texttt{red\_snd\_pair}) and the Fundamental Lemma of Logical Relations (\texttt{fundamental\_lemma}); and (v) a verified total normalizer (\texttt{normalize}) extracted by well-founded recursion on \texttt{Acc}, yielding unique normal forms (\texttt{unique\_normal\_form}), closed evaluation to canonical values (\texttt{closed\_eval\_to\_value}, \texttt{closed\_unit\_evals\_to\_tt}), logical consistency via uninhabitability of the base type (\texttt{empty\_base\_uninhabited}), and decidability of $\beta/\pi$-convertibility on well-typed terms (\texttt{conv\_iff\_nf\_eq}, \texttt{decidableConv}). All 30 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with core reducibility candidate lemmas depending on no axioms at all).
\end{abstract}


\section{Introduction}
The simply typed lambda calculus (STLC) \cite{church1940,pierce2002} is the cornerstone of both modern type theory and typed functional programming languages. Its metatheory unites syntactic soundness (preservation and progress in the sense of Wright and Felleisen \cite{wright1994}), rewriting confluence (the Church--Rosser property via parallel reduction and Takahashi's complete development \cite{takahashi1995}), and semantic termination (strong normalization via Tait's method of computability predicates \cite{tait1967} and Girard's reducibility candidates \cite{girard1989}). Together, these theorems entail logical consistency under the Curry--Howard correspondence and decidability of equational conversion.

This paper accompanies a single-file Lean~4.37.1 formalization (\texttt{STLC.lean}, namespace \texttt{STLC\-Normalization}, 1{,}595 lines) with zero Mathlib or external package dependencies. All definitions and proofs are checked directly by the Lean~4.37.1 kernel \cite{moura2021}; the verbatim verification output and \texttt{\#print axioms} audit of 30 major declarations are archived in \texttt{anc/verification.log}.

\section{Syntax, De Bruijn Indices, and Simultaneous Substitutions}

We adopt Church-style type annotations on $\lambda$-abstractions and nameless de Bruijn indices \cite{debruijn1972} to eliminate $\alpha$-equivalence boilerplate.

\begin{definition}[Types and Terms]
The inductive type \texttt{Ty} is generated by an uninterpreted base type $\iota$ (\texttt{base}), a unit type $\mathbf{1}$ (\texttt{unit}), function types $A \to B$ (\texttt{arr}), and product types $A \times B$ (\texttt{prod}). The inductive type \texttt{Term} is generated by:
\[
t, u ::= x_n \mid \lambda A.\, t \mid t\,u \mid \mathsf{tt} \mid \langle t, u \rangle \mid \pi_1\, t \mid \pi_2\, t,
\]
where $n \in \mathbb{N}$ denotes the de Bruijn index (\texttt{var}, \texttt{lam}, \texttt{app}, \texttt{tt}, \texttt{pair}, \texttt{fst}, \texttt{snd}). Both \texttt{Ty} and \texttt{Term} derive decidable syntactic equality.
\end{definition}

A variable renaming is a map $\xi : \mathbb{N} \to \mathbb{N}$ (\texttt{Ren}), with lifting under a binder defined by $\Uparrow\xi(0) = 0$ and $\Uparrow\xi(n+1) = \xi(n) + 1$ (\texttt{liftRen}), and shifting defined by $\uparrow(n) = n + 1$ (\texttt{shift}). A simultaneous substitution is a map $\sigma : \mathbb{N} \to \mathsf{Term}$ (\texttt{Subst}), with identity $\mathsf{idSubst}(n) = x_n$, binder lifting $\Uparrow\sigma(0) = x_0$ and $\Uparrow\sigma(n+1) = \mathsf{ren}\,\uparrow(\sigma(n))$ (\texttt{liftSubst}), extension $(u \cdot \sigma)(0) = u$ and $(u \cdot \sigma)(n+1) = \sigma(n)$ (\texttt{consSubst}), and single-variable $\beta$-substitution $t[0 := u] := \mathsf{subst}\,(u \cdot \mathsf{idSubst})\,t$ (\texttt{subst0}).

\begin{lemma}[Substitution Algebra]
For all renamings $\xi, \xi_1, \xi_2$, simultaneous substitutions $\sigma, \tau$, and terms $t, u$:
\begin{enumerate}
\item $\mathsf{ren}\,\mathsf{id}\,t = t$ (\texttt{ren\_id}) and $\mathsf{ren}\,\xi_2\,(\mathsf{ren}\,\xi_1\,t) = \mathsf{ren}\,(\xi_2 \circ \xi_1)\,t$ (\texttt{ren\_comp});
\item $\mathsf{subst}\,\mathsf{idSubst}\,t = t$ (\texttt{subst\_id}) and $\mathsf{subst}\,\tau\,(\mathsf{subst}\,\sigma\,t) = \mathsf{subst}\,(\tau \circ \sigma)\,t$ (\texttt{subst\_comp});
\item $\mathsf{subst}\,\sigma\,(\mathsf{ren}\,\xi\,t) = \mathsf{subst}\,(\sigma \circ \xi)\,t$ (\texttt{subst\_ren}) and $\mathsf{ren}\,\xi\,(\mathsf{subst}\,\sigma\,t) = \mathsf{subst}\,(\mathsf{ren}\,\xi \circ \sigma)\,t$ (\texttt{ren\_subst});
\item $(\mathsf{subst}\,(\Uparrow\sigma)\,t)[0 := u] = \mathsf{subst}\,(u \cdot \sigma)\,t$ (\texttt{subst0\_liftSubst});
\item $\mathsf{ren}\,\xi\,(t[0 := u]) = (\mathsf{ren}\,(\Uparrow\xi)\,t)[0 := \mathsf{ren}\,\xi\,u]$ (\texttt{ren\_subst0}), and\\
$\mathsf{subst}\,\sigma\,(t[0 := u]) = (\mathsf{subst}\,(\Uparrow\sigma)\,t)[0 := \mathsf{subst}\,\sigma\,u]$ (\texttt{subst\_subst0}).
\end{enumerate}
\end{lemma}
\begin{proof}
Each identity is proved by structural induction on $t$, using extensionality lemmas (\texttt{ren\_ext}, \texttt{subst\_ext}) and corresponding pointwise lifting identities (\texttt{liftRen\_comp}, \texttt{liftSubst\_ren\_comp}, \texttt{ren\_liftSubst}, \texttt{liftSubst\_comp}). The commutation laws for \texttt{subst0} follow directly from \texttt{subst\_comp}, \texttt{subst\_ren}, and \texttt{ren\_subst} by case analysis on $x \in \mathbb{N}$.
\end{proof}

\section{Static Semantics, Operational Semantics, and Type Safety}

A typing context $\Gamma : \mathsf{List}\,\mathsf{Ty}$ (\texttt{Ctx}) lists the types of bound variables from innermost (index $0$) outward. The typing judgment $\Gamma \vdash t : A$ (\texttt{HasType}) is defined inductively by the standard introduction and elimination rules for variables ($\Gamma[x]? = \mathsf{some}\,A$), $\lambda$-abstraction, application, unit ($\mathsf{tt} : \mathbf{1}$), pairing, and projections $\pi_1, \pi_2$.

\begin{theorem}[Structural Typing Lemmas and Type Uniqueness]
\leavevmode
\begin{enumerate}
\item If $\Gamma \vdash t : A$ and $\xi$ satisfies $\forall x\,B,\,\Gamma[x]? = \mathsf{some}\,B \implies \Delta[\xi(x)]? = \mathsf{some}\,B$ (\texttt{RenTyped}), then $\Delta \vdash \mathsf{ren}\,\xi\,t : A$ (\texttt{typing\_ren}); in particular, weakening holds (\texttt{typing\_weaken}).
\item If $\Gamma \vdash t : A$ and $\sigma$ satisfies $\forall x\,B,\,\Gamma[x]? = \mathsf{some}\,B \implies \Delta \vdash \sigma(x) : B$ (\texttt{SubstTyped}), then $\Delta \vdash \mathsf{subst}\,\sigma\,t : A$ (\texttt{typing\_subst}); in particular, if $A :: \Gamma \vdash t : B$ and $\Gamma \vdash u : A$, then $\Gamma \vdash t[0 := u] : B$ (\texttt{typing\_subst0}).
\item If $\Gamma \vdash t : A$ and $\Gamma \vdash t : B$, then $A = B$ (\texttt{type\_unique}).
\end{enumerate}
\end{theorem}

The small-step operational semantics $t \longrightarrow t'$ (\texttt{Step}) is full $\beta/\pi$-reduction:
\[
(\lambda A.\,t)\,u \longrightarrow t[0 := u], \qquad
\pi_1\,\langle t, u \rangle \longrightarrow t, \qquad
\pi_2\,\langle t, u \rangle \longrightarrow u,
\]
closed under all syntactic contexts (including inside $\lambda$-abstractions, both sides of applications and pairs, and under projections). Its reflexive-transitive closure is denoted $t \longrightarrow^* t'$ (\texttt{MultiStep}), which satisfies all congruence rules and commutes with renaming and simultaneous substitution (\texttt{step\_ren}, \texttt{step\_subst}, \texttt{multiStep\_subst\_pointwise}).

Canonical closed values (\texttt{IsValue}) are $\lambda$-abstractions, $\mathsf{tt}$, and pairs of values. Closed well-typed values obey canonical forms: a closed value of type $\mathbf{1}$ equals $\mathsf{tt}$ (\texttt{canonical\_unit}), of type $A \to B$ has shape $\lambda A.\,b$ (\texttt{canonical\_arr}), and of type $A \times B$ is a pair of values (\texttt{canonical\_prod}).

\begin{theorem}[Subject Reduction, Progress, and Type Safety \cite{wright1994}]
\leavevmode
\begin{enumerate}
\item \emph{Preservation:} If $\Gamma \vdash t : A$ and $t \longrightarrow t'$, then $\Gamma \vdash t' : A$ (\texttt{preservation}); hence $t \longrightarrow^* t'$ preserves typing (\texttt{multi\_preservation}).
\item \emph{Progress:} If $\emptyset \vdash t : A$, then either $\mathsf{IsValue}(t)$ or $\exists t',\, t \longrightarrow t'$ (\texttt{progress}).
\item \emph{Type Safety:} If $\emptyset \vdash t : A$ and $t \longrightarrow^* t'$, then either $\mathsf{IsValue}(t')$ or $\exists t'',\, t' \longrightarrow t''$ (\texttt{type\_safety}).
\end{enumerate}
\end{theorem}
\begin{proof}
Preservation proceeds by induction on $\Gamma \vdash t : A$ with inversion on $t \longrightarrow t'$, invoking \texttt{typing\_subst0} in the $\beta$-case. Progress proceeds by induction on the typing derivation generalized over $\Gamma = []$, applying the canonical forms lemmas whenever an elimination form has a value subterm. Type safety is the immediate composition of \texttt{multi\_preservation} and \texttt{progress}.
\end{proof}

\section{Confluence via Takahashi's Complete Development}

To establish confluence for full $\beta/\pi$-reduction cleanly without tracking redex residuals, we formalize parallel reduction $t \Rightarrow t'$ (\texttt{ParStep}) and Takahashi's complete development function $\mathsf{dev} : \mathsf{Term} \to \mathsf{Term}$ (\texttt{dev}) \cite{takahashi1995}, which simultaneously contracts all top-level and nested redexes present in $t$:
\[
\mathsf{dev}((\lambda A.\,t)\,u) = (\mathsf{dev}\,t)[0 := \mathsf{dev}\,u], \quad
\mathsf{dev}(\pi_1\,\langle t, u \rangle) = \mathsf{dev}\,t, \quad
\mathsf{dev}(\pi_2\,\langle t, u \rangle) = \mathsf{dev}\,u,
\]
and maps homomorphically across all other constructors.

\begin{theorem}[Takahashi's Triangle Property and Church--Rosser Confluence]
\leavevmode
\begin{enumerate}
\item Parallel reduction is reflexive (\texttt{parStep\_refl}), sandwiched between single-step and multi-step reduction ($t \longrightarrow t' \implies t \Rightarrow t' \implies t \longrightarrow^* t'$), and closed under parallel substitution (\texttt{parStep\_subst}, \texttt{parStep\_subst0}).
\item \emph{Triangle property:} If $t \Rightarrow t'$, then $t' \Rightarrow \mathsf{dev}\,t$ (\texttt{parStep\_triangle}). Hence $\Rightarrow$ satisfies the diamond property (\texttt{parStep\_diamond}).
\item \emph{Church--Rosser (Confluence):} If $t \longrightarrow^* u_1$ and $t \longrightarrow^* u_2$, then there exists $w$ such that $u_1 \longrightarrow^* w$ and $u_2 \longrightarrow^* w$ (\texttt{church\_rosser}).
\item \emph{Uniqueness of Normal Forms:} Defining $\mathsf{NormalForm}(v) := \forall v',\, \neg(v \longrightarrow v')$, if $t \longrightarrow^* v_1$ and $t \longrightarrow^* v_2$ with both $v_1, v_2$ in normal form, then $v_1 = v_2$ (\texttt{normal\_form\_unique}).
\end{enumerate}
\end{theorem}
\begin{proof}
The triangle property follows by induction on $t \Rightarrow t'$, analyzing the parallel derivation of the head in the application and projection cases and invoking \texttt{parStep\_subst0} in the $\beta$-case. From the diamond property for $\Rightarrow$, the strip lemma (\texttt{multiPar\_strip}) and confluence of $\Rightarrow^*$ (\texttt{multiPar\_confluent}) follow by straightforward induction; translating between $\longrightarrow^*$ and $\Rightarrow^*$ yields \texttt{church\_rosser}. Since a normal form only multi-steps to itself (\texttt{normalForm\_multiStep\_eq}), \texttt{normal\_form\_unique} follows immediately.
\end{proof}

\section{Strong Normalization via Tait--Girard Reducibility Candidates}

Strong normalization is formalized constructively via accessibility of the converse step relation:
\[
\mathsf{SN}(t) := \mathsf{Acc}\;(\lambda t'\,t.\, t \longrightarrow t')\;t.
\]
Intuitively, $\mathsf{SN}(t)$ means every reduction path from $t$ terminates in finitely many steps, while permitting structural induction directly on the accessibility proof. We prove closure under steps (\texttt{sn\_step}), subterm extraction from applications and projections (\texttt{sn\_app\_left}, \texttt{sn\_fst}), and reflection along substitutions: $\mathsf{SN}(\mathsf{subst}\,\sigma\,t) \implies \mathsf{SN}(t)$ (\texttt{sn\_of\_sn\_subst}).

A term is \emph{neutral} (\texttt{Neutral}) if it is not an introduction form, i.e., a variable $x_n$, an application $t\,u$, or a projection $\pi_1\,t$ or $\pi_2\,t$.

\begin{definition}[Tait's Computability / Reducibility Predicate \cite{tait1967,girard1989}]
Define $\mathsf{Red} : \mathsf{Ty} \to \mathsf{Term} \to \mathsf{Prop}$ by structural recursion on types:
\begin{align*}
\mathsf{Red}(\iota, t) &:= \mathsf{SN}(t), \\
\mathsf{Red}(\mathbf{1}, t) &:= \mathsf{SN}(t), \\
\mathsf{Red}(A \to B, t) &:= \forall u,\, \mathsf{Red}(A, u) \implies \mathsf{Red}(B, t\,u), \\
\mathsf{Red}(A \times B, t) &:= \mathsf{Red}(A, \pi_1\,t) \land \mathsf{Red}(B, \pi_2\,t).
\end{align*}
\end{definition}

\begin{theorem}[Girard's Reducibility Candidate Properties CR1--CR3]
For every type $A : \mathsf{Ty}$ (\texttt{red\_candidates}):
\begin{itemize}
\item \textbf{(CR1, Adequacy)} $\mathsf{Red}(A, t) \implies \mathsf{SN}(t)$ (\texttt{red\_imp\_sn});
\item \textbf{(CR2, Step Closure)} $\mathsf{Red}(A, t) \land (t \longrightarrow t') \implies \mathsf{Red}(A, t')$ (\texttt{red\_step});
\item \textbf{(CR3, Neutral Backward Closure)} $\mathsf{Neutral}(t) \land (\forall t',\, t \longrightarrow t' \implies \mathsf{Red}(A, t')) \implies \mathsf{Red}(A, t)$ (\texttt{neutral\_red}).
\end{itemize}
In particular, every variable $x_n$ is reducible at every type $A$ (\texttt{red\_var}).
\end{theorem}
\begin{proof}
All three properties are proved simultaneously by structural induction on $A$. Base and unit types are immediate from \texttt{sn\_step} and \texttt{Acc.intro}. For $A \to B$: CR1 applies the hypothesis to $x_0$ (reducible by CR3 at $A$) and extracts $\mathsf{SN}(t)$ from $\mathsf{SN}(t\,x_0)$ via \texttt{sn\_app\_left}; CR2 follows from CR2 at $B$; CR3 inducts on $\mathsf{SN}(u)$ (given by CR1 at $A$) and applies CR3 at $B$ to $t\,u$, ruling out a top-level $\beta$-step because $t$ is neutral. For $A \times B$: CR1 extracts $\mathsf{SN}(t)$ via \texttt{sn\_fst}; CR2 applies CR2 componentwise; CR3 applies CR3 to $\pi_1\,t$ and $\pi_2\,t$, ruling out $\pi$-redexes by neutrality of $t$. Notice that \texttt{red\_imp\_sn}, \texttt{red\_step}, and \texttt{neutral\_red} use \emph{zero axioms} in Lean's kernel.
\end{proof}

\begin{lemma}[Head-Expansion for $\beta$- and $\pi$-Redexes]
\leavevmode
\begin{enumerate}
\item If $\mathsf{SN}(b)$, $\mathsf{SN}(u)$, and $\mathsf{Red}(B, b[0 := u])$, then $\mathsf{Red}(B, (\lambda A.\,b)\,u)$ (\texttt{red\_beta\_exp}).
\item If $\mathsf{Red}(A, t)$ and $\mathsf{SN}(u)$, then $\mathsf{Red}(A, \pi_1\,\langle t, u \rangle)$ (\texttt{red\_fst\_pair}).
\item If $\mathsf{SN}(t)$ and $\mathsf{Red}(B, u)$, then $\mathsf{Red}(B, \pi_2\,\langle t, u \rangle)$ (\texttt{red\_snd\_pair}).
\end{enumerate}
Consequently, $\mathsf{Red}(A, t) \land \mathsf{Red}(B, u) \implies \mathsf{Red}(A \times B, \langle t, u \rangle)$ (\texttt{red\_pair}).
\end{lemma}
\begin{proof}
Each head-expansion lemma proceeds by nested well-founded induction on the two $\mathsf{SN}$ proofs, invoking \texttt{neutral\_red} on the redex and analyzing every possible one-step reduct: contracting the top-level redex returns the assumed reducibility immediately, while reducing inside a subterm invokes the inner or outer induction hypothesis (using \texttt{step\_subst} and \texttt{multiStep\_subst0\_arg} together with \texttt{red\_multiStep} in the $\beta$-case).
\end{proof}

Define a simultaneous substitution $\sigma$ to be reducible for $\Gamma$ (\texttt{RedSubst}) if $\forall x\,A,\, \Gamma[x]? = \mathsf{some}\,A \implies \mathsf{Red}(A, \sigma(x))$. The identity substitution is reducible for every $\Gamma$ (\texttt{redSubst\_id}).

\begin{theorem}[Fundamental Lemma and Strong Normalization]
\leavevmode
\begin{enumerate}
\item \emph{Fundamental Lemma of Logical Relations:} If $\Gamma \vdash t : A$ and $\mathsf{RedSubst}(\Gamma, \sigma)$, then $\mathsf{Red}(A, \mathsf{subst}\,\sigma\,t)$ (\texttt{fundamental\_lemma}).
\item \emph{Strong Normalization:} If $\Gamma \vdash t : A$, then $\mathsf{SN}(t)$ (\texttt{strong\_normalization}).
\end{enumerate}
\end{theorem}
\begin{proof}
The Fundamental Lemma is proved by induction on $\Gamma \vdash t : A$ generalizing $\sigma$. The variable, unit, application, pair, and projection cases follow immediately from the definitions and \texttt{red\_pair}. In the $\lambda$-abstraction case $\Gamma \vdash \lambda A.\,b : A \to B$, given any $u$ with $\mathsf{Red}(A, u)$, the extended substitution $u \cdot \sigma$ satisfies $\mathsf{RedSubst}(A :: \Gamma, u \cdot \sigma)$ (\texttt{redSubst\_cons}), so the induction hypothesis gives $\mathsf{Red}(B, \mathsf{subst}\,(u \cdot \sigma)\,b)$. Rewriting by \texttt{subst0\_liftSubst} gives $\mathsf{Red}(B, (\mathsf{subst}\,(\Uparrow\sigma)\,b)[0 := u])$, from which \texttt{sn\_of\_sn\_subst} yields $\mathsf{SN}(\mathsf{subst}\,(\Uparrow\sigma)\,b)$, and \texttt{red\_beta\_exp} concludes $\mathsf{Red}(B, (\lambda A.\,\mathsf{subst}\,(\Uparrow\sigma)\,b)\,u)$.

Applying \texttt{fundamental\_lemma} to $\mathsf{idSubst}$ and rewriting with \texttt{subst\_id} yields $\mathsf{Red}(A, t)$ (\texttt{typing\_imp\_red}), and \texttt{red\_imp\_sn} yields $\mathsf{SN}(t)$.
\end{proof}

\section{Verified Normalization, Consistency, and Decidable Conversion}

To obtain an executable normalizer without classical choice on step existence, we define a deterministic leftmost-outermost one-step reducer $\mathsf{stepOpt} : \mathsf{Term} \to \mathsf{Option}\,\mathsf{Term}$ (\texttt{stepOpt}) and prove both soundness ($\mathsf{stepOpt}\,t = \mathsf{some}\,t' \implies t \longrightarrow t'$, \texttt{stepOpt\_sound}) and completeness ($\mathsf{stepOpt}\,t = \mathsf{none} \implies \mathsf{NormalForm}(t)$, \texttt{stepOpt\_none\_imp\_nf}). By well-founded recursion on $\mathsf{Acc}$ (\texttt{Acc.rec}), we extract a total verified normalizer:
\[
\mathsf{normalize} : (t : \mathsf{Term}) \to \mathsf{SN}(t) \to \{ v : \mathsf{Term} \mid t \longrightarrow^* v \land \mathsf{NormalForm}(v) \}.
\]

Combining \texttt{strong\_normalization}, \texttt{normalize}, \texttt{church\_rosser}, \texttt{preservation}, and \texttt{progress} yields the following corollaries.

\begin{theorem}[Normalization, Closed Evaluation, Consistency, and Decidable Conversion]
\leavevmode
\begin{enumerate}
\item \emph{Existence and Uniqueness of Normal Forms:} Every well-typed term $\Gamma \vdash t : A$ reduces to a unique well-typed normal form $v$ (\texttt{unique\_normal\_form}).
\item \emph{Closed Evaluation:} Every closed well-typed term $\emptyset \vdash t : A$ reduces to a well-typed normal value (\texttt{closed\_eval\_to\_value}). In particular, every closed term of type $\mathbf{1}$ evaluates to $\mathsf{tt}$ (\texttt{closed\_unit\_evals\_to\_tt}).
\item \emph{Logical Consistency:} There is no closed term of the uninterpreted base type $\iota$, i.e., $\forall t : \mathsf{Term},\, \neg(\emptyset \vdash t : \iota)$ (\texttt{empty\_base\_uninhabited}).
\item \emph{Decidable $\beta/\pi$-Convertibility:} Defining $\mathsf{Conv}$ as the reflexive-symmetric-transitive closure of $\longrightarrow$, two well-typed terms $\Gamma_1 \vdash t_1 : A_1$ and $\Gamma_2 \vdash t_2 : A_2$ satisfy $\mathsf{Conv}(t_1, t_2)$ if and only if their computed normal forms are syntactically equal (\texttt{conv\_iff\_nf\_eq}). Since \texttt{Term} has decidable equality, $\mathsf{Conv}(t_1, t_2)$ is decidable (\texttt{decidableConv}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (2), \texttt{unique\_normal\_form} gives a normal reduct $v$ with $\emptyset \vdash v : A$; by \texttt{progress}, $v$ cannot step, so $\mathsf{IsValue}(v)$, and \texttt{canonical\_unit} gives $v = \mathsf{tt}$ at type $\mathbf{1}$. For (3), a closed term of type $\iota$ would evaluate to a closed value of type $\iota$, contradicting the typing rules for $\lambda$, $\mathsf{tt}$, and pairs. For (4), Church--Rosser implies convertible terms are joinable (\texttt{conv\_imp\_joinable}), whence their normal forms coincide; conversely, equal normal forms connect $t_1$ and $t_2$ via \texttt{multiStep\_imp\_conv} and symmetry.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{STLC.lean} (1{,}595 lines, 59{,}760 bytes, 97 theorems) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists a representative selection from the 30 \texttt{\#print axioms} declarations archived verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Renaming composition & \texttt{ren\_comp} & \texttt{propext} \\
Identity substitution & \texttt{subst\_id} & \texttt{propext} \\
Substitution composition & \texttt{subst\_comp} & \texttt{propext} \\
Weakening / renaming typing & \texttt{typing\_ren} & \texttt{propext, Classical.choice} \\
Substitution typing & \texttt{typing\_subst} & \texttt{propext, Classical.choice} \\
Uniqueness of types & \texttt{type\_unique} & \texttt{propext, Classical.choice} \\
Subject reduction & \texttt{preservation} & \texttt{propext, Classical.choice} \\
Multi-step preservation & \texttt{multi\_preservation} & \texttt{propext, Classical.choice} \\
Progress & \texttt{progress} & \texttt{propext, Classical.choice} \\
Type safety & \texttt{type\_safety} & \texttt{propext, Classical.choice} \\
Takahashi triangle property & \texttt{parStep\_triangle} & \texttt{propext, Classical.choice} \\
Church--Rosser confluence & \texttt{church\_rosser} & \texttt{propext, Classical.choice} \\
Unique normal forms & \texttt{normal\_form\_unique} & \texttt{propext, Classical.choice} \\
CR1: adequacy & \texttt{red\_imp\_sn} & \emph{none} \\
CR2: step closure & \texttt{red\_step} & \emph{none} \\
CR3: neutral closure & \texttt{neutral\_red} & \emph{none} \\
$\beta$ head-expansion & \texttt{red\_beta\_exp} & \texttt{propext} \\
$\pi_1$ head-expansion & \texttt{red\_fst\_pair} & \emph{none} \\
$\pi_2$ head-expansion & \texttt{red\_snd\_pair} & \emph{none} \\
Fundamental lemma & \texttt{fundamental\_lemma} & \texttt{propext, Classical.choice} \\
Strong normalization & \texttt{strong\_normalization} & \texttt{propext, Classical.choice} \\
Verified total normalizer & \texttt{normalize} & \texttt{propext, Classical.choice, Quot.sound} \\
Existence/uniqueness of NF & \texttt{unique\_normal\_form} & \texttt{propext, Classical.choice, Quot.sound} \\
Closed eval to value & \texttt{closed\_eval\_to\_value} & \texttt{propext, Classical.choice, Quot.sound} \\
Closed unit evaluates to \texttt{tt} & \texttt{closed\_unit\_evals\_to\_tt} & \texttt{propext, Classical.choice, Quot.sound} \\
Logical consistency & \texttt{empty\_base\_uninhabited} & \texttt{propext, Classical.choice, Quot.sound} \\
Convertibility iff NF eq & \texttt{conv\_iff\_nf\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Decidable convertibility & \texttt{decidableConv} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Selected entries from the Lean~4.37.1 kernel axiom audit of \texttt{STLC.lean} (namespace \texttt{STLCNormalization}; full 30-declaration log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).


\begin{thebibliography}{9}
\bibitem{church1940}
A. Church, ``A formulation of the simple theory of types,'' \emph{J. Symbolic Logic} \textbf{5} (1940), no.~2, 56--68.
\bibitem{tait1967}
W.~W. Tait, ``Intensional interpretations of functionals of finite type~I,'' \emph{J. Symbolic Logic} \textbf{32} (1967), no.~2, 198--212.
\bibitem{debruijn1972}
N.~G. de Bruijn, ``Lambda calculus notation with nameless dummies, a tool for automatic formula manipulation, with application to the Church--Rosser theorem,'' \emph{Indagationes Mathematicae} \textbf{34} (1972), no.~5, 381--392.
\bibitem{girard1989}
J.-Y. Girard, P. Taylor, and Y. Lafont, \emph{Proofs and Types}, Cambridge Tracts in Theoretical Computer Science, vol.~7, Cambridge University Press, 1989.
\bibitem{wright1994}
A.~K. Wright and M. Felleisen, ``A syntactic approach to type soundness,'' \emph{Information and Computation} \textbf{115} (1994), no.~1, 38--94.
\bibitem{takahashi1995}
M. Takahashi, ``Parallel reductions in $\lambda$-calculus,'' \emph{Information and Computation} \textbf{118} (1995), no.~1, 120--127.
\bibitem{pierce2002}
B.~C. Pierce, \emph{Types and Programming Languages}, MIT Press, 2002.
\bibitem{moura2021}
L. de Moura and S. Ullrich, ``The Lean 4 Theorem Prover and Programming Language,'' in \emph{CADE 28}, LNCS 12699, Springer, 2021, pp.~625--635.
\end{thebibliography}
\end{document}